\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp Randomness Bounds for Online Unbounded Knapsack},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\E}{\mathbb{E}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\fracpart}[1]{\{#1\}}

\title{Sharp Randomness Bounds for Online Unbounded Knapsack}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In simple online unbounded knapsack, an algorithm may pack any feasible
number of copies of each arriving item and seeks to maximize the final
load. Against an oblivious adversary, we prove that the optimal randomized
competitive ratio is \(c=1+\ln 2\), matching the lower bound of
B\"ockenhauer et al. For ratio \(c+\eps\), we determine the infimum
of the worst-case expected bit cost up to additive \(o(1)\).
The leading term is \((1-1/c)\log_2(1/\eps)\). The bounded terms include
a constant from the binary digits of \(1/c\) and a nonconstant periodic
function of \(\log_2(1/\eps)\). The lower bound controls the probabilities
of individual terminal bit strings on a single finite input, even when
the algorithm chooses when to read bits in response to arrivals.
A matching construction samples a threshold from a finite binary tree
and fills the remaining capacity at the first item of size at most
\(1/2\). We also determine the exact competitive ratio for every hard
bit budget. With two bits the optimum is \(\sqrt{44/3}-2\).
\end{abstract}

\section{Introduction}

A single item of size just above \(1/2\) poses a stopping problem.
Accepting it rules out every larger item, but rejecting it risks an
empty knapsack if the input ends. An item of size at most \(1/2\) changes
this problem in two ways. It may fill space left by an earlier acceptance, and the
algorithm may pack several copies if it has waited. We show that a
threshold rule for the stopping problem retains its guarantee through
this change. We then use the stopping problem to identify how much
randomness any near-optimal algorithm must spend.

B\"ockenhauer et al.~\cite{onlineKnapsack} proved a lower bound of
\(1+\ln 2\) and an upper bound below \(1.7353\) for the randomized
competitive ratio of simple online unbounded knapsack. They left the
exact ratio open. We attain their lower bound using fair coins.
Our algorithm has finite expected bit cost on each finite input, yet
no optimal fair-coin algorithm can bound that expectation uniformly over inputs.
Our main result quantifies how the cost diverges as the competitive
ratio approaches the optimum.

\subsection{Model and notation}

An input \(I=(x_1,\ldots,x_m)\) is a finite sequence of sizes in
\((0,1]\). On seeing \(x_i\), the algorithm irrevocably chooses an
integer \(n_i\ge 0\) subject to
\(\sum_{h=1}^i n_hx_h\le 1\). It knows neither the horizon \(m\) nor
whether the current arrival is the last. The value \(\ALG_A(I)\) of
algorithm \(A\) is its final load \(\sum_{i=1}^m n_ix_i\), and
\(\OPT(I)\) is the maximum feasible load with full knowledge of \(I\).
Both values are zero on the empty input. The adversary fixes the input
independently of the algorithm's randomness. We call \(A\)
\(r\)-competitive if
\[
    \E[\ALG_A(I)]\ \ge\ \frac{\OPT(I)}{r}
    \qquad\text{for every finite input }I .
\]

In the unrestricted model the algorithm may use any source of
randomness. For bit bounds its only source is a sequence of independent
fair bits. It may decide when to read the next bit using all observations
and bits seen so far. Each decision must finish almost surely. We
charge for every bit read, including bits read before the first
arrival, and allow free deterministic computation and exact comparisons.
Write \(L_A(I)\) for the total number of bits read. A hard budget of
\(b\) bits allows at most \(b\) reads on any execution. For the expected
budget, set
\[
    c=1+\ln 2,\qquad \alpha=\frac1c,\qquad q=1-\alpha,
    \qquad
    B(\eps)=\inf_{A}\ \sup_I \E[L_A(I)],
\]
where the infimum ranges over \((c+\eps)\)-competitive fair-coin
algorithms. We use \(\ln\) for natural logarithms and \(\log_2\) for
binary logarithms.

\subsection{Results}

Choose the terminating binary expansion at dyadic numbers. Define
\[
    \alpha=\sum_{j\ge 1} b_j2^{-j},\qquad b_j\in\{0,1\},
    \qquad K=\sum_{j\ge 1}j b_j2^{-j}.
\]
For \(v\in\mathbb R\), write \(\fracpart{v}=v-\lfloor v\rfloor\) and put
\[
    F(v)=\lfloor v\rfloor+2\bigl(1-2^{-\fracpart{v}}\bigr).
\]

\begin{theorem}[Optimal ratio and expected bits]\label{thm:expected}
The optimal unrestricted randomized competitive ratio is \(c\).
A fair-coin algorithm attains \(c\) with finite expected bit cost on
each finite input. No algorithm attaining \(c\) with fair bits has
uniformly bounded expected bit cost. As \(\eps\downarrow 0\),
\begin{equation}\label{eq:main}
    B(\eps)=K+qF(z)+o(1),\qquad
    z=\log_2\!\left(\frac{qc^2}{2\eps}\right).
\end{equation}
The estimate holds also when \(z\) approaches integers from either side.
\end{theorem}

The correction to \(K+qz\) is \(q(F(z)-z)\) up to \(o(1)\).
It vanishes at integers and equals \(q(3/2-\sqrt{2})\) at
half-integers. Its period of one corresponds to halving the allowed
slack \(\eps\).

\begin{theorem}[Hard bit budget]\label{thm:hard}
For every integer \(b\ge 0\), let \(N=2^b\). The optimal competitive
ratio \(R_b\) under a hard budget of \(b\) fair bits is the unique
\(r\in[c,2]\) satisfying
\begin{equation}\label{eq:hard}
    \frac{kr}{2N}\left(1+\frac rN\right)^{N-k}=1,
    \qquad k=\left\lceil\frac Nr\right\rceil .
\end{equation}
In particular, \(R_0=R_1=2\) and \(R_2=\sqrt{44/3}-2\).
\end{theorem}

The two budgets differ even in their leading terms. As shown in
Corollary~\ref{cor:comparison} of Section~\ref{sec:comparison}, the
least hard budget for ratio \(c+\eps\) is \(z+O(1)\). Allowing a
bound in expectation reduces the leading term by a factor of
\(q=1-1/c\), approximately \(0.4094\).

\subsection{Prior work and proof strategy}

\paragraph{Online knapsack.}
B\"ockenhauer et al.~\cite[Theorems 1--4, Corollary 2, and Section 6]{onlineKnapsack}
established the unrestricted bounds above, proved optimality of
\(2\) for zero or one bit, and achieved \(24/13\) with two bits.
Theorem~\ref{thm:hard} gives the two-bit optimum
\(1.829708\ldots\) and treats all larger budgets by the same equation.

\paragraph{Online selection.}
Call an item \emph{large} if its size exceeds \(1/2\) and \emph{small}
otherwise. On large items alone the problem is online selection with
one unit of supply, zero cost, and values in \((1/2,1]\).
The lower endpoint \(1/2\) is convenient as a threshold, although an
item of that size admits two copies. For the value range \([1/2,1]\),
the randomized static price of Sun et al.~\cite[Theorem 1, Eq.~(4)]{sun}
has distribution function \((1+\ln(2x))/c\). We use this law to
attain \(c\).

The finite-supply selection problem also gives the equation and prices
for Theorem~\ref{thm:hard}. In the linear-cost specialization of
Tan et al.~\cite[preprint, Section 4.4, Eqs.~(24)--(26) and Corollary 3]{tan},
take zero marginal cost, capacity \(N\), and price bounds \(1/2\)
and \(1\). The price ratio is then \(2\), and their index
\(\tau+1\) becomes \(k=\lceil N/r\rceil\).
Their equation becomes \((1+r/N)^{N-k}=2N/(kr)\), as in
\eqref{eq:hard}. The same specialization appears in
Sun et al.~\cite[Lemma 1, Eq.~(3)]{sun}. We give the resulting prices
explicitly in Section~\ref{sec:hard}.

To see the connection, consider \(N\) equally likely thresholds
\(t_1\le\cdots\le t_N\), with repetitions allowed. Replace each large
arrival \(x\) by \(N\) consecutive buyers of value \(x\). A seller with
\(N\) units posts price \(t_j\) for the \(j\)th sale. If \(h\) units
have sold before this block, the seller sells exactly the units with
indices \(j>h\) and \(t_j\le x\). Induction over blocks identifies these
indices with the threshold choices that first accept at \(x\).
Thus the total value of served buyers divided by \(N\) equals the
expected load. The offline optimum divided by \(N\) is the maximum
arrival size, since one block can exhaust the supply. A lower bound
for general buyer sequences need not apply to these blocks. We prove
necessity directly on knapsack inputs and show separately that the
prices extend to inputs containing small items.

\paragraph{Adaptive random bits.}
The cost of sampling a prescribed finite distribution by fair bits is
governed by the binary expansions of its probabilities, by the
Knuth--Yao theorem~\cite{knuthYao}. See also
Saad et al.~\cite[Theorem 2.9]{saad}. Here the online guarantee itself
must constrain the distribution. In Section~\ref{sec:prefix} we use
all stopping prefixes of a single increasing input to bound the probability
\(a\) of accepting the first item and the sum of squared probabilities
of all other terminal bit strings. In Section~\ref{sec:threshold} we
prove a converse construction for prescribed finite masses, including
the step that handles small items. Section~\ref{sec:bits} uses the
binary digits of \(a\) to account for the first decision. For the
remaining strings, the sum of squares determines the optimal mix of
two adjacent depths to within a vanishing cost. This distinction
between the two classes produces both \(K\) and the periodic term in
\eqref{eq:main}.

\section{A constraint from stopping prefixes}\label{sec:prefix}

For a positive integer \(m\), put \(\delta=1/(2m)\) and consider
the input \(I_m\) with
\[
     x_i=\frac12+i\delta,\qquad 1\le i\le m.
\]
Every execution can accept at most one copy in total. For an
\(r\)-competitive algorithm let \(w_i\) be the probability of accepting
at \(i\) on \(I_m\). Set \(a=w_1\) and
\(y_i=r\sum_{h=1}^i w_hx_h\). The algorithm sees the same history
through arrival \(i\) whether or not the input stops there. The
offline value on that prefix is \(x_i\), so \(y_i\ge x_i\) for all
\(i\). In particular \(ra\ge 1\). For \(i\ge 2\) we have
\(x_i\le y_{i-1}+\delta\), giving
\[
     y_i+\delta
      =y_{i-1}+\delta+rw_ix_i
      \le (y_{i-1}+\delta)(1+rw_i).
\]
Since \(y_m\ge 1\) and
\(y_1+\delta=ra/2+(ra+1)\delta\le (ra/2)(1+4\delta)\), iteration yields
\begin{equation}\label{eq:prefix}
     1\le (1+4\delta)\frac{ra}{2}\prod_{i=2}^m(1+rw_i).
\end{equation}

We will keep track of the error in linearizing the logarithm. For
\(u\ge 0\), put
\begin{equation}\label{eq:h}
     h(u)=u-\ln(1+u)=\int_0^u\frac{t}{1+t}\,dt,
     \qquad
     \frac{u^2}{2(1+u)}\le h(u)\le\frac{u^2}{2}.
\end{equation}
The bounds follow by replacing the denominator in the integral by
\(1+u\) and \(1\), respectively. Taking logarithms in
\eqref{eq:prefix} and using \(\sum_{i=2}^m w_i\le 1-a\) gives
\[
      0\le 4\delta+\ln(ra/2)+r(1-a)
       =4\delta+r-c-h(ra-1).
\]
As \(m\) is arbitrary and \(h\ge 0\), this proves \(r\ge c\) for
any source of randomness. We next retain the logarithmic error for
each individual string of bits.

\begin{lemma}[Terminal strings]\label{lem:strings}
Fix \(I_m\) and an \(r\)-competitive fair-coin algorithm with finite
expected bit cost on \(I_m\). The terminal strings on which the
algorithm accepts the first arrival have total probability \(a\).
Let \(p_j\) be the individual probabilities of all other terminal
strings, including those on which the algorithm never accepts. Then
\begin{equation}\label{eq:strings}
     h(ra-1)+\sum_j h(rp_j)\le r-c+4\delta .
\end{equation}
\end{lemma}

\begin{proof}
With \(I_m\) fixed, the bits determine the execution. The strings of
all bits read by the end of the input are prefix-free, since reaching
the end after a given string is independent of the unread bits. A
string of length \(d\) therefore has probability \(2^{-d}\). Finite
expected cost implies that these strings cover probability one. This
description includes bits read after acceptance.

For \(i\ge 2\), let \(J_i\) index the strings accepting at \(i\).
These sets are disjoint and \(\sum_{j\in J_i}p_j=w_i\). Expanding
finite products and passing to the limit gives
\[
     1+rw_i\le\prod_{j\in J_i}(1+rp_j).
\]
Including a factor for each string that never accepts can only enlarge
the product. All logarithmic sums converge because
\(0\le\ln(1+rp_j)\le rp_j\) and \(\sum_jp_j=1-a\). Hence
\eqref{eq:prefix} implies
\begin{align*}
     0&\le 4\delta+\ln(ra/2)+\sum_j\ln(1+rp_j)\\
      &=4\delta+r-c-h(ra-1)-\sum_j h(rp_j).
\end{align*}
This is \eqref{eq:strings}.
\end{proof}

The lemma places all the probabilities on the same finite input.
In particular, the algorithm need not sample a decision rule before
the first arrival. The input length \(m\) will depend only on the
desired slack in the ratio.

\section{Thresholds for arbitrary knapsack inputs}\label{sec:threshold}

Draw \(T\) in \([1/2,1]\). Until a small item appears, accept one copy
of the first item of size at least \(T\), if such an item arrives, and
reject all other large items. At the first small item, pack as many
copies as fit in the remaining capacity, even if a large item was
accepted earlier. Reject every subsequent item.

\subsection{Filling at the first small item}

For large items, the relevant quantity is the expected threshold
contributed by branches that accept by the time the maximum size
appears. The same quantity suffices to handle a small item.

\begin{lemma}\label{lem:small}
Suppose \(c\le r\le 2\) and
\begin{equation}\label{eq:moment}
     M(x):=\E[T\ind_{\{T\le x\}}]\ge \frac{x}{r}
     \qquad (1/2\le x\le 1).
\end{equation}
Then the threshold algorithm is \(r\)-competitive.
\end{lemma}

\begin{proof}
For a nonempty input of large items, the largest size \(x\) equals
\(\OPT(I)\). Every branch with \(T\le x\) accepts an item of size at
least \(T\). Thus \eqref{eq:moment} gives the desired bound.

Suppose the first small item has size \(s\), and let \(V\) be the load
after packing copies of it. The remaining space is less than \(s\).
A branch that accepted earlier has load at least \(T\), and a branch
that waited reaches \(\lfloor 1/s\rfloor s\). Hence
\begin{equation}\label{eq:fill}
     V\ge\max\bigl\{1-s,\min\{T,\lfloor 1/s\rfloor s\}\bigr\}.
\end{equation}
Since \(\OPT(I)\le 1\), it suffices to prove \(\E[V]\ge 1/r\).
The term \(1-s\) proves this for \(s\le 1-1/r\).

It remains to treat \(1-1/r<s\le 1/2\). Here \(r\ge c>3/2\), so
\(s>1/3\) and exactly two copies fit in an empty knapsack. Write
\[
      U=2s,\qquad A=\Pr(T=1/2),\qquad P=\Pr(T>U).
\]
The gain \(V-T\) on the atom at \(1/2\) is at least
\(1-s-1/2=(1-U)/2\). On \(1/2<T\le U\) it is nonnegative, and on
\(T>U\) the loss is at most \(1-U\), by \eqref{eq:fill}. Averaging,
\begin{equation}\label{eq:gain}
      \E[V]\ge M(1)+(1-U)(A/2-P).
\end{equation}
We show that the atom compensates for the entire upper tail.
Evaluating \eqref{eq:moment} at \(1/2\) gives \(A\ge 1/r\), while at
\(U\) it gives
\[
      \frac{U}{r}\le M(U)\le \frac A2+U(1-P-A).
\]
Consequently
\[
    P-\frac A2
       \le 1-\frac1r-A\left(\frac32-\frac{1}{2U}\right)
       \le \frac1r\left(r-1-\frac32+\frac{1}{2U}\right),
\]
where the last inequality uses \(A\ge 1/r\) and \(3/2-1/(2U)>0\).
Put \(y=r-1\in(1/2,1]\). Since
\(U>2y/(1+y)\),
\[
      \frac32-\frac{1}{2U}-y
        \ge \frac32-\frac{1+y}{4y}-y
        =\frac{(1-y)(4y-1)}{4y}\ge 0.
\]
Thus \(P\le A/2\), and \eqref{eq:gain} gives
\(\E[V]\ge M(1)\ge 1/r\). This includes the endpoint \(s=1/2\).
\end{proof}

\subsection{Assigning thresholds to finite branch probabilities}

\begin{lemma}\label{lem:assign}
Let \(c\le r\le 2\) and let \(a,p_1,\ldots,p_\ell\) be probabilities
summing to one, with \(ra\ge 1\) and \(p_i>0\). If
\begin{equation}\label{eq:product}
     \frac{ra}{2}\prod_{i=1}^{\ell}(1+rp_i)\ge 1,
\end{equation}
there is an \(r\)-competitive threshold algorithm with these branch
probabilities. The branch of mass \(a\) may consist of several leaves.
\end{lemma}

\begin{proof}
Give mass \(a\) threshold \(1/2\). In any fixed order of the remaining
masses, set
\begin{equation}\label{eq:assign}
      S_0=\frac a2,\qquad
      t_i=\min\{1,rS_{i-1}\},\qquad
      S_i=S_{i-1}+p_it_i \quad (1\le i\le\ell).
\end{equation}
The thresholds \(t_i\) are nondecreasing and at least \(1/2\).
As long as \(rS_{i-1}<1\), the next step multiplies \(rS_{i-1}\)
by \(1+rp_i\). Once \(rS_i\ge 1\), all later partial sums retain
that inequality. It follows from \eqref{eq:product} that
\(rS_\ell\ge 1\), also when the list is empty.

For \(x\in[1/2,1]\), if \(t_i\) is the first threshold strictly above
\(x\), then \(rM(x)=rS_{i-1}\ge t_i>x\). If none exists,
\(rM(x)=rS_\ell\ge 1\). Lemma~\ref{lem:small} applies.
\end{proof}

The logarithm of the product in \eqref{eq:product} is
\begin{equation}\label{eq:identity}
      \ln(ra/2)+\sum_i\ln(1+rp_i)
       =r-c-h(ra-1)-\sum_i h(rp_i).
\end{equation}
Thus the sufficient condition for a finite tree and the necessary
condition of Lemma~\ref{lem:strings} differ only by the mesh term
\(4\delta\) in the bound on the sum of the \(h\)-terms.

\subsection{Attainment of the unrestricted optimum}\label{sec:unrestricted}

Use the static price law of Sun et al.~\cite[Theorem 1]{sun} with
lower and upper values \(1/2\) and \(1\). It places mass \(1/c\) at
\(1/2\) and has density \(1/(ct)\) on \((1/2,1]\). The total mass
is \((1+\ln 2)/c=1\), and
\[
      M(x)=\frac{1}{2c}+\int_{1/2}^x\frac{t}{ct}\,dt=\frac xc.
\]
Lemma~\ref{lem:small} and the lower bound in Section~\ref{sec:prefix}
prove optimality.

For a fair-bit implementation, use a single uniform \(W\) on \([0,1]\).
Whenever a large item of size \(x\) arrives while the algorithm is still
waiting, accept it if
\[
      W\le \Pr(T\le x)=\frac{1+\ln(2x)}{c}.
\]
Reveal binary digits of \(W\) only as needed, retaining all previous
digits. On a fixed input of length \(m\) there are at most \(m\)
possible cutoffs, and equality with any one has probability zero.
After \(d\) bits, at most two dyadic intervals of length \(2^{-d}\)
per cutoff contain that cutoff in their closures. If the interval
specified by the bits contains no cutoff in its closure, every
comparison is resolved. Thus
\(\Pr(L_A(I)>d)\le \min\{1,2m\,2^{-d}\}\), which is summable in \(d\).
This establishes finite expected cost for each input.

\section{The expected number of bits}\label{sec:bits}

We first derive two bounds on the contribution of a class of leaves
to expected depth. For the strings that accept the first item, we
will use only their total probability. For the other strings, we
will also use the sum of their squared probabilities.

\subsection{Two bounds on expected depth}

For \(0\le u\le 1\), define
\[
      H(u)=\sum_{d=0}^{\infty}
          \bigl(u-2^{-d}\lfloor 2^d u\rfloor\bigr).
\]
Each summand lies in \([0,2^{-d})\), so the series converges uniformly.
The next lemma is the single-outcome form of the binary expansion
principle of Knuth and Yao~\cite{knuthYao}. We include a proof because
we will apply the bound to just one class of leaves in a possibly
infinite tree.

\begin{lemma}\label{lem:digits}
A class of leaves of total mass \(u\) in a fair-bit tree contributes
at least \(H(u)\) to expected depth. For \(u<1\) with binary digits
\(u_j\),
\begin{equation}\label{eq:digits}
      H(u)=\sum_{j\ge 1}j u_j2^{-j}.
\end{equation}
In particular \(H(\alpha)=K\). The function \(H\) is lower
semicontinuous and right-continuous on its domain.
\end{lemma}

\begin{proof}
The class mass at depths at most \(d\) is a multiple of \(2^{-d}\),
hence at most \(2^{-d}\lfloor 2^du\rfloor\). The remaining mass is
at least the \(d\)th summand of \(H(u)\). Summing over \(d\ge 0\)
counts the probability of each leaf once per level of its depth.
For \(u<1\), truncating the binary expansion gives
\[
     u-2^{-d}\lfloor 2^du\rfloor=\sum_{j>d}u_j2^{-j}.
\]
Interchanging the two nonnegative sums proves \eqref{eq:digits}.
Each summand of \(H\) increases linearly between multiples of
\(2^{-d}\) and drops to zero at those multiples. It is therefore
lower semicontinuous and right-continuous. Uniform convergence
preserves both properties.
\end{proof}

For the second class, a leaf at depth \(d\) has mass \(2^{-d}\), so
its contribution to the sum of squares per unit mass is \(2^{-d}\).
The line through the points \((2^{-n},n)\) and
\((2^{-n-1},n+1)\) gives the following bound.

\begin{lemma}\label{lem:depths}
Let a class of leaves have individual masses \(p_j=2^{-d_j}\), total
mass \(Q=\sum_jp_j\), and \(C=\sum_jp_j^2\). For every integer
\(n\ge 0\),
\begin{equation}\label{eq:depths}
     \sum_j p_jd_j\ \ge\ (n+2)Q-2^{n+1}C.
\end{equation}
Equality holds if all depths belong to \(\{n,n+1\}\).
\end{lemma}

\begin{proof}
On nonnegative integers \(d\), the function
\(g(d)=d-(n+2)+2^{n+1-d}\) vanishes at \(n,n+1\). Its successive
difference is \(g(d+1)-g(d)=1-2^{n-d}\), negative before \(n\) and
positive after \(n\). Thus \(g(d)\ge 0\). Summing
\(p_jg(d_j)\ge 0\) gives \eqref{eq:depths}.
\end{proof}

\subsection{Lower bound on a single input}\label{sec:lower}

Fix \(r=c+\eps\) for sufficiently small \(\eps>0\). It suffices to
consider \(r\)-competitive fair-coin algorithms with finite worst-case
expected bit cost. For any such algorithm, use
\(I_m\) with \(m=\lceil\eps^{-2}\rceil\), so
\(\delta\le\eps^2/2\). Retain \(a,p_j\) from
Lemma~\ref{lem:strings} and write
\[
      Q=1-a,\qquad C=\sum_jp_j^2,\qquad
      \eta=\sup_j rp_j
\]
with \(\eta=0\) for an empty class. By \eqref{eq:strings},
\begin{equation}\label{eq:slack}
      h(ra-1)+\sum_j h(rp_j)\le\eps+4\delta .
\end{equation}
Every argument of \(h\) in \eqref{eq:slack} is in \([0,2]\), where
\eqref{eq:h} gives \(h(u)\ge u^2/6\). Since all terms are
nonnegative, \(ra-1=O(\sqrt{\eps})\) and \(\eta=O(\sqrt{\eps})\).
Using \eqref{eq:h} again with the sharper denominator \(1+\eta\)
for the individual strings gives
\begin{align}
      a&=\alpha+O(\sqrt{\eps}),\qquad Q=q+O(\sqrt{\eps}),
             \label{eq:firstmass}\\
      C&\le \frac{2(1+\eta)}{r^2}(\eps+4\delta)
        \le \frac{2\eps}{c^2}\bigl(1+O(\sqrt{\eps})\bigr).
             \label{eq:squares}
\end{align}
All constants are independent of the algorithm.

By Lemma~\ref{lem:digits} the first class contributes at least
\(H(a)\ge K-o(1)\). This estimate is uniform because the interval
in \eqref{eq:firstmass} shrinks to \(\alpha\) and \(H\) is lower
semicontinuous there. For the remaining strings choose
\(n=\lfloor z\rfloor\), where \(z\) is as in \eqref{eq:main}.
Then \(2\eps/c^2=q2^{-z}\) and \(n\ge 0\) for small \(\eps\).
Applying Lemma~\ref{lem:depths} and \eqref{eq:squares} yields
\begin{align*}
     \sum_j p_jd_j
       &\ge q(n+2)-q2^{n+1-z}
               -O\bigl((n+2)\sqrt{\eps}\bigr)\\
       &=q\bigl(n+2(1-2^{-\fracpart{z}})\bigr)-o(1)
        =qF(z)-o(1).
\end{align*}
Here \(2^{n-z}\le 1\) and \(n=O(\log_2(1/\eps))\). Adding the two
contributions on \(I_m\) and taking the infimum proves
\(B(\eps)\ge K+qF(z)-o(1)\). In particular \(B(\eps)\to\infty\).
Any \(c\)-competitive fair-coin algorithm qualifies for every
positive \(\eps\), so its expected cost cannot be uniformly bounded.

\subsection{A matching finite tree}\label{sec:tree}

To see how to attain the depth bound, consider a class of mass \(Q\)
with fraction \(\theta\) of this mass at depth \(D+1\) and the rest at
depth \(D\). Its sum of squares per unit mass is
\(2^{-D}(1-\theta/2)\), and its mean depth within the class is
\(D+\theta\). We choose the two parameters to meet a slightly reduced
version of the bound in \eqref{eq:squares}. The reduction will cover
the error in rounding the first mass and in replacing \(r\) by \(c\).

Again take \(r=c+\eps\) and define
\begin{align*}
     C_*&=\frac{2\eps}{c^2}(1-\sqrt{\eps}),&
     v&=\log_2(q/C_*),\\
     D&=\lfloor v\rfloor,&
     \theta&=2\bigl(1-2^{-\fracpart{v}}\bigr).
\end{align*}
Then \(D\to\infty\), \(2^{-D}=O(\eps)\), \(0\le\theta<1\), and
\begin{equation}\label{eq:mix}
      2^{-D}(1-\theta/2)=C_*/q,\qquad D+\theta=F(v).
\end{equation}
Round the mass for threshold \(1/2\) upward by setting
\[
      a=2^{-D}\lceil 2^D\alpha\rceil,\qquad Q=1-a .
\]
For small enough \(\eps\) we have \(\alpha\le a<1\), \(ra>1\),
\(a-\alpha=O(\eps)\), and \(0<Q\le q\).

\paragraph{Building the tree.}
Identify a string of length \(d\) with its half-open dyadic interval
of length \(2^{-d}\) in \([0,1)\). Starting at zero, partition
\([0,a)\) into one interval of length \(2^{-j}\) for each nonzero
binary digit of \(a\), in increasing order of \(j\). The preceding
lengths sum to a multiple of \(2^{-j}\), so every interval is
dyadic. All depths are at most \(D\). Give these leaves threshold
\(1/2\). Their contribution to expected depth is exactly \(H(a)\)
by \eqref{eq:digits}.

Partition \([a,1)\) into \(M=Q2^D\) intervals of length \(2^{-D}\).
Bisect \(k=\lceil\theta M\rceil\) of them, which is possible because
\(0\le k\le M\). Together the intervals partition \([0,1)\) and give
a complete prefix tree. The leaves outside \([0,a)\) have masses
\(p_j\) with
\begin{align}
      C=\sum_jp_j^2
        &=(M-k)2^{-2D}+2k\,2^{-2(D+1)}\notag\\
        &=Q2^{-D}\left(1-\frac{k}{2M}\right)
         \le Q2^{-D}(1-\theta/2)\le C_* ,
         \label{eq:treeC}
\end{align}
by \eqref{eq:mix} and \(Q\le q\).

\paragraph{Checking the competitive ratio.}
By \eqref{eq:identity}, \eqref{eq:h}, and \eqref{eq:treeC},
\begin{align*}
      \ln(ra/2)+\sum_j\ln(1+rp_j)
        &=\eps-h(ra-1)-\sum_jh(rp_j)\\
        &\ge\eps-\tfrac12(ra-1)^2-\tfrac12r^2C_*\\
        &\ge\eps^{3/2}-O(\eps^2)>0
\end{align*}
for sufficiently small \(\eps\). The last line uses \(ra-1=O(\eps)\)
and \(r^2/c^2=1+O(\eps)\). Lemma~\ref{lem:assign} now specifies the
remaining thresholds. They can even be chosen rational. Both \(ra>1\)
and \eqref{eq:product} hold strictly, so by continuity they still hold
with a rational \(r'\in(c,r)\) sufficiently close to \(r\). Using
\(r'\) in \eqref{eq:assign} gives rational thresholds on the same
dyadic tree and preserves the required guarantee.

\paragraph{Counting the bits.}
The algorithm can sample the entire leaf on the first arrival. On
every nonempty input its expected cost is
\begin{align*}
     H(a)+QD+k2^{-D}
       &=H(a)+Q(D+\theta)+O(2^{-D})\\
       &=H(a)+QF(v)+O(2^{-D}).
\end{align*}
As \(a\) approaches \(\alpha\) from above, right-continuity gives
\(H(a)=K+o(1)\). Also,
\[
     v-z=-\log_2(1-\sqrt{\eps})=O(\sqrt{\eps}).
\]
The left limit of \(F\) at each integer equals its value there, and
on each open unit interval \(F'(v)=2\ln(2)\,2^{-\fracpart{v}}\).
Thus \(F\) is globally Lipschitz with constant \(2\ln 2\). It follows
that \(F(v)=F(z)+O(\sqrt{\eps})\) even when the two arguments lie on
opposite sides of an integer. Since \(Q=q+O(\eps)\) and
\(F(v)=O(\log_2(1/\eps))\), the cost is \(K+qF(z)+o(1)\).
Together with Sections~\ref{sec:unrestricted} and~\ref{sec:lower},
this proves Theorem~\ref{thm:expected}.

\section{A hard budget of fair bits}\label{sec:hard}

\begin{proof}[Proof of Theorem~\ref{thm:hard}]
Pad the random tape to \(b\) bits whether or not the algorithm reads
them all. Fixing the tape gives one of \(N=2^b\) equally likely
deterministic branches, with repetitions allowed. For \(r>0\) let
\[
     f_k(r)=\frac{kr}{2N}\left(1+\frac rN\right)^{N-k}
       \quad(1\le k\le N),\qquad
     G(r)=\max_{1\le k\le N}f_k(r).
\]

\emph{Necessity.}
On the ascending input \(I_m\), let \(k\) branches accept the first
item. We have \(k\ge 1\) since \(ra=rk/N\ge 1\). For every later
arrival, the \(Nw_i\) branches accepting there satisfy
\(1+rw_i\le(1+r/N)^{Nw_i}\). Include one further factor \(1+r/N\)
for each branch that never accepts. By \eqref{eq:prefix},
\[
      1\le(1+4\delta)f_k(r)\le(1+4\delta)G(r).
\]
The function \(G\) is independent of \(m\), even though the number
of branches accepting the first item may change with \(m\). Letting
\(m\to\infty\) gives \(G(r)\ge 1\).

\emph{The unique root.}
Each \(f_k\) is continuous and strictly increasing for \(r>0\).
Their finite maximum has both properties. For \(k<N\),
\[
     \ln f_k(c)
        <\ln\!\left(\frac{ck}{2N}\right)+c(1-k/N)\le 0.
\]
The strict step uses \(\ln(1+c/N)<c/N\). The last step uses
\(\ln u\le u-1\) at \(u=ck/N\) and \(c=1+\ln 2\).
Also \(f_N(c)=c/2<1\), whereas \(G(2)\ge f_N(2)=1\).
Thus \(G(r)=1\) has a unique root in \((c,2]\).

For \(1\le k<N\),
\[
      \frac{f_{k+1}(r)}{f_k(r)}
         =\frac{1+1/k}{1+r/N}.
\]
This ratio is greater than one for \(k<N/r\), equal to one for
\(k=N/r\), and less than one for \(k>N/r\). Hence on \([c,2]\)
one maximizing index is \(k=\lceil N/r\rceil\), including the tie
case and \(N=1\). This identifies the root with the solution of
\eqref{eq:hard}.

\emph{Attainment.}
At this root take \(a=k/N\) and \(N-k\) other masses equal to \(1/N\).
Then \(ra\ge 1\) and \eqref{eq:product} holds with equality.
Lemma~\ref{lem:assign} gives the thresholds
\begin{equation}\label{eq:geometric}
      t_j=
      \begin{cases}
          1/2, & 1\le j\le k,\\[3pt]
          \displaystyle\frac{kr}{2N}
             \left(1+\frac rN\right)^{j-k-1}, & k<j\le N .
      \end{cases}
\end{equation}
Indeed, in \eqref{eq:assign} the initial value is
\(rS_0=(1+r/N)^{-(N-k)}\). Inductively,
\(rS_i=(1+r/N)^{i-(N-k)}\) for \(0\le i\le N-k\), since this value
is below one until the final step. The second line of
\eqref{eq:geometric} is empty when \(k=N\). When \(k=N/r<N\), its
first entry also equals \(1/2\), in agreement with the tie between
\(k\) and \(k+1\). A uniform index sampled with \(b\) bits now realizes
the ratio on all inputs.

For \(N=1,2\) we have \(G(2)=1\). For \(N=4\),
\(f_3(2)=9/8>1\), so \(c<r<2\) and \(\lceil 4/r\rceil=3\).
Solving \((3r/8)(1+r/4)=1\) gives \(r=\sqrt{44/3}-2\).
\end{proof}

\section{Comparison of the two budgets}\label{sec:comparison}

The scale \(z\) in Theorem~\ref{thm:expected} also has a direct
interpretation in terms of the hard budget. Let \(b_{\min}(\eps)\)
be the least integer \(b\) for which \(R_b\le c+\eps\).

\begin{corollary}\label{cor:comparison}
As \(b\to\infty\),
\[
       R_b=c+\frac{qc^2}{2}\,2^{-b}+O(2^{-2b}).
\]
Consequently \(b_{\min}(\eps)=z+O(1)\) and
\(B(\eps)/b_{\min}(\eps)\to q\) as \(\eps\downarrow 0\).
\end{corollary}

\begin{proof}
Write \(N=2^b\), \(r=R_b\), and \(k=\lceil N/r\rceil\).
Taking logarithms in \eqref{eq:hard} and using \eqref{eq:identity}
gives the exact relation
\[
       r-c=h(rk/N-1)+(N-k)h(r/N).
\]
Since \(0\le rk/N-1<r/N\) and \(r\le 2\), \eqref{eq:h} first gives
\(r-c=O(N^{-1})\). Thus \(k/N=1/r+O(N^{-1})=\alpha+O(N^{-1})\).
The same bounds in \eqref{eq:h} imply
\(h(u)=u^2/2+O(u^3)\) as \(u\downarrow 0\). Substitution yields
\[
       r-c=O(N^{-2})+
            \bigl(qN+O(1)\bigr)
            \left(\frac{c^2}{2N^2}+O(N^{-3})\right),
\]
which proves the expansion. Since \(R_b>c\) for each fixed \(b\),
the least feasible budget tends to infinity. Applying the expansion
at that budget and the preceding one gives
\(b_{\min}(\eps)=\log_2(qc^2/(2\eps))+O(1)\).
Now use \eqref{eq:main} and \(F(z)=z+O(1)\).
\end{proof}

The factor \(q\) is the limiting probability of passing up the first
item on a fine ascending input. With a hard budget, every branch can
be represented by a string of the same length. With an expected
budget, the algorithm can assign short strings to much of the mass
that accepts immediately. Only the complementary mass needs a mean
depth growing like \(\log_2(1/\eps)\). Lemma~\ref{lem:strings} and
the construction in Section~\ref{sec:tree} show that delaying bit
reads in response to arrivals cannot improve the resulting cost by
a fixed positive amount as \(\eps\) tends to zero.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}